\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.13in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{ink}{HTML}{143856}
\definecolor{accent}{HTML}{006C69}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={Packing exposed simplices and the margins of top-k retrieval}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\B}{\mathbb B}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Gap}{G}
\newcommand{\Mar}{M}
\newcommand{\loc}{H}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\aff}{aff}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\spanop}{span}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Packing exposed simplices and the\\[4pt] margins of top-$k$ retrieval\par}
\vspace{9pt}
{\small Research manuscript \quad $\cdot$ \quad 27 December 2026}
\end{center}
\begin{abstract}
How far apart can the last selected and the first rejected scores be if every
$k$-subset of $n$ objects must be attainable? For the largest uniform gap in
dimension $D\ge 2k$, we prove
\[
 c_k n^{-2k/\lfloor D/(2k)\rfloor}
 \ \le\ \Gap_D(n,k)\ \le\ C_k n^{-2k/(D-k)}.
\]
Both bounds hold, up to constants, for the zero-threshold signed margin
in dimension $D+1$. Thus for fixed $k$ and $2k\le D=o(\log n)$, the
logarithm of the reciprocal margin has order $(\log n)/D$. The upper
bound packs portions of exposed simplices on the boundary of a parallel
body. A density argument and an affine change of coordinates control
degenerate simplices. The construction combines trigonometric moment curves
with a product-distance bound from totally real number fields. Its power of
$n$ is sharp for fixed products of these curves when queries support the
whole product. The optimal power for unrestricted embeddings remains open
for $k\ge2$.
\end{abstract}

\section{The question}

Fix integers $1\le k<n$ and put $[n]=\{1,\ldots,n\}$. An object is a unit
vector $v_i$, and its score for a unit query $u$ is $\ip u{v_i}$. We study
two extremal quantities. For an unordered set of winners the largest
uniform ranking gap is
\begin{equation}\label{eq:gap}
 \Gap_D(n,k)=\max_{v_i\in\mathbb S^{D-1}}
 \min_{S\in\binom{[n]}k}\ \max_{u\in\mathbb S^{D-1}}
 \left(\min_{i\in S}\ip u{v_i}-\max_{j\notin S}\ip u{v_j}\right).
\end{equation}
With zero as a common decision threshold, the largest signed margin is
\begin{equation}\label{eq:margin}
 \Mar_d(n,k)=\max_{v_i\in\mathbb S^{d-1}}
 \min_{S\in\binom{[n]}k}\ \max_{u\in\mathbb S^{d-1}}
 \min\left\{\min_{i\in S}\ip u{v_i},\ \min_{j\notin S}(-\ip u{v_j})\right\}.
\end{equation}
In both definitions the objects are shared by all queries. A gap $g$
preserves the winning set under arbitrary score errors of magnitude
strictly below $g/2$. This gives a geometric question independent of how
a model learns its vectors.

\begin{theorem}\label{th:main}
For every $k\ge1$ there are positive constants $c_k,C_k$ depending
only on $k$ such that, for $D\ge2k$ and $n>k$, each of
$F=\Gap_D(n,k)$ and $F=\Mar_{D+1}(n,k)$ satisfies
\begin{equation}\label{eq:main}
 c_k n^{-2k/\lfloor D/(2k)\rfloor}\le F\le C_k n^{-2k/(D-k)}.
\end{equation}
For $k=1$ the lower bound can be replaced by $c\, n^{-2/(D-1)}$.
\end{theorem}

For example, one can place $n$ objects in $\R^4$ so that every pair
can be selected with gap at least $c n^{-4}$. In every placement some
pair has gap at most $C n^{-2}$. The same powers apply to the signed
margin in $\R^5$.

\begin{corollary}\label{cor:log}
Fix $k$. Along every sequence $2k\le D=o(\log n)$, both quantities in
Theorem~\ref{th:main} satisfy
\[
 \log(1/F)=\Theta_k\big((\log n)/D\big).
\]
\end{corollary}
\begin{proof}
The exponent on the right of \eqref{eq:main} is at least $2k/D$.
Since $\lfloor x\rfloor\ge x/2$ for $x\ge1$, the exponent on the left is
at most $8k^2/D$. The additive constants after taking logarithms are
absorbed because $(\log n)/D\to\infty$.
\end{proof}

\begin{corollary}[Dimension at a prescribed gap]\label{cor:dimension}
Fix $k$ and let $d_*(n,\varepsilon)$ denote the least dimension
attaining gap $\varepsilon$ or greater in \eqref{eq:gap}.
The following estimate also holds if the least dimension is defined
using \eqref{eq:margin} instead. For some $\varepsilon_k\in(0,1)$
and all $0<\varepsilon\le\varepsilon_k$,
\[
 d_*(n,\varepsilon)
 =\Theta_k\left(1+\frac{\log n}{\log(1/\varepsilon)}\right).
\]
In particular, gap $1/\log n$ costs $\Theta_k(\log n/\log\log n)$
dimensions as $n\to\infty$.
\end{corollary}
\begin{proof}
Take $c_k\le1\le C_k$ in \eqref{eq:main}. Choose $\varepsilon_k$
so that $\log(c_k/\varepsilon)$ and $\log(C_k/\varepsilon)$ are both
between $\tfrac12\log(1/\varepsilon)$ and $2\log(1/\varepsilon)$.
For sufficiency take $D=2kt$ with
$t=\lceil 2k\log n/\log(c_k/\varepsilon)\rceil$ and use the lower
bound, adding one dimension for signed queries. Conversely, pad an
optimal placement by zeros to dimension $D=\max(2k,d_*)$ for the
gap, or to $D+1$ for the signed margin. The upper bound gives
$D-k\ge 2k\log n/\log(C_k/\varepsilon)$. Use $D\le 2k\,d_*$.
\end{proof}

\paragraph{Relation to previous work.}
Weller et al.~\cite{weller} study the capacity of a single vector to
represent retrieval patterns. Wang et al.~\cite{wang} give a
$2k$-dimensional construction for exact inner-product retrieval and
study a positive score gap. For signed retrieval, \eqref{eq:margin} is the
restricted-dimension margin of the complete membership matrix $S_{n,k}$
in Bangachev et al.~\cite{bbkp}. They identify the dimension scale
$k\log(n/k)$ for a margin of order $1/\sqrt{k}$ in the sparse regime
and point out a gap below that scale in their Section~5.

For fixed $k\ge2$ let $d\to\infty$ with $d=o(\log n)$.
Their Theorem~1.5 bounds the signed margin from above by
$\exp(-\Omega_k((\log n)/d))$. The guarantee in their Theorem~1.6
has scale $\exp(-\Theta_k((\log n)/\sqrt d))$ because the dimension
before the quadratic lift is of order $\sqrt d$.
Our construction replaces $\sqrt d$ by $d$ in this exponent,
matching the order of the logarithm in this regime.
The exponents in \eqref{eq:main} still differ for $k\ge2$, and the
constants are not uniform in $k$.

\paragraph{Geometry of the proof.}
A query for $S$ already exposes the centroid of $S$ among all
$k$-set centroids. Counting those points would leave a boundary of
dimension $D-1$ to pack. We instead expose the whole $(k-1)$-simplex
with a gap, then use its interior to account for $k-1$ of the boundary
dimensions. The resulting exponent has denominator $D-k$.
Sections~\ref{sec:expose}--\ref{sec:upper} prove this estimate.
Sections~\ref{sec:lower} and~\ref{sec:sharp} give the construction and
its sharpness under an additional support condition.

\newpage
\section{From ranking to exposed faces}\label{sec:expose}

Write $\B^D$ for the closed Euclidean unit ball. The upper bound
will hold for objects in $\B^D$, even when their norms differ.
A set of indices $S$ is \emph{exposed with gap $g$} if some unit
vector $u$ and number $b$ satisfy
\begin{equation}\label{eq:face}
  \ip u{x_i}=b\quad(i\in S),\qquad \ip u{x_j}\le b-g\quad(j\notin S).
\end{equation}
The equality on the left is essential for packing entire faces.
This same condition occurs in the study of uniform distributions on
sparse supports. In the terminology of Zucchet et al.~\cite{zucchet},
the on-support variation is zero and the geometric margin is at least
$g$. The following lemma obtains that equality from ordinary ranking
under a size assumption.

\begin{lemma}\label{lem:face}
Let $x_1,\ldots,x_n\in\R^D$ and $n\ge D+2k+1$. Suppose that every
$k$-set has a unit query with ranking gap at least $g>0$.
Then every $k$-set is exposed with gap $g$. For $k\ge2$ every vertex
of each such simplex has distance at least $g$ from the affine hull
of the other vertices of that simplex.
\end{lemma}
\begin{proof}
Fix $S$. Write $z=\sum_{i\in S}a_i x_i$ with $\sum a_i=1$ and let
$y$ be any convex combination of the points outside $S$.
By Carath\'eodory's theorem we may represent $y$ on a set $J$
of at most $D+1$ outside indices. Choose a $k$-set containing
$I=\{i\in S:a_i>0\}$, avoiding $(S\setminus I)\cup J$.
There are enough unused indices outside $S\cup J$ to complete this choice.
For its query $u$, let $b$ be the largest rejected score. Then
\[
 \ip u z\ge b+g\sum_{i\in I}a_i\ge b+g,\qquad \ip u y\le b .
\]
Thus $\dist(\aff\{x_i:i\in S\},\conv\{x_j:j\notin S\})\ge g$.
Choose a closest pair $z_*,y_*$ on the two sets, which exists by
compactness of the convex hull and closedness of the affine hull.
Then $u_*=(z_*-y_*)/\norm{z_*-y_*}$ is orthogonal to the direction
space of the affine hull and satisfies $\ip{u_*}{y-y_*}\le0$ on
the convex hull. This proves \eqref{eq:face}.

For the last assertion, take $z$ in the affine hull of $S\setminus\{i\}$
and $y=x_i$. Use the positive coefficients of $z$ as the required
indices and complete the query outside $S$. The same inequality gives
$\norm{z-x_i}\ge g$.
\end{proof}

\section{Packing and normalization}\label{sec:pack}

For a $k$-set $S$ let $F_S=\conv\{x_i:i\in S\}$ and put $p=k-1$.
Volume on an affine $p$-plane is its induced Euclidean measure, with
$\vol_0$ of a point equal to one. The next estimate allows the family
of faces to be incomplete.

\begin{lemma}[Packing exposed simplices]\label{lem:pack}
Suppose $x_i\in\B^D$, $D\ge2k$, and every $S$ in a nonempty family
$\mathcal F$ of $k$-sets satisfies \eqref{eq:face} for the same
$0<g\le2$. Assume the $F_S$ are $p$-simplices. Then
\begin{equation}\label{eq:pack}
 \sum_{S\in\mathcal F}\vol_p(F_S)
 \le A_k^D\, g^{-(D-k)/2}
\end{equation}
for a constant $A_k$ independent of $D$ and the family.
\end{lemma}
\begin{proof}
Let $u_S$ be the normal in \eqref{eq:face} and let $E_S$ be the
half-sized copy of $F_S$ about its centroid. Every barycentric
coordinate in $E_S$ is at least $1/(2k)$. For different $S,T$ and
$x\in E_S$, $y\in E_T$, the presence of a vertex in $T\setminus S$
gives $\ip{u_S}{x-y}\ge g/(2k)$. Interchanging $S,T$ gives
\[
 \norm{(x+u_S)-(y+u_T)}^2
 =\norm{x-y}^2+\norm{u_S-u_T}^2+2\ip{u_S-u_T}{x-y}
 \ge 2g/k.
\]
Thus the open $r$-neighborhoods of $E_S+u_S$ are disjoint for
$r=\sqrt{g/(8k)}\le1/2$. All these translated simplices lie on
the boundary of $K=\conv\{x_i\}+\B^D$, by their support equations.

Translate $K$ so that $\B^D\subset K\subset3\B^D$. The open
$r$-neighborhood of its boundary lies in
$(1+r)K\setminus(1-r)K$ because each point of $(1-r)K$ carries a closed
$r$-ball inside $K$, and $K+r\B^D\subset(1+r)K$.
Writing $\kappa_j=\vol_j(\B^j)$, this shell has volume at most
\[
 ((1+r)^D-(1-r)^D)3^D\kappa_D\le C^D r\kappa_D .
\]
Each neighborhood contains the product of the translated simplex
and an open normal ball of dimension $D-p$. Its volume is therefore
at least $2^{-p}\vol_p(F_S)\kappa_{D-p} r^{D-p}$.
Sum these inequalities, use $\kappa_D\le 2^p\kappa_{D-p}$ by slicing,
and note that $D-p-1=D-k$.
\end{proof}

The weights in \eqref{eq:pack} can be small when the points are
almost flat in several independent directions. We find a subset
with many simplices of comparable volume, and rescale it so that their
volumes are bounded below. For those same simplices the rescaling also
enlarges the gap.

For a finite set $B$ of at least $k$ points put
\[
 W(B)=\max_{\substack{S\subset B\\ |S|=k}} p!\,\vol_p(\conv S).
\]
Here and below we freely identify points with their indices. Constants
in $\lesssim_k$ and $\gtrsim_k$ depend only on $k$.

\begin{lemma}[Selecting and rescaling simplices]\label{lem:normalize}
Let $k\ge2$ and let $X\subset\B^D$ consist of $n$ points. Assume each
$k$-set is a simplex of minimum altitude at least $g>0$ and is exposed
with gap $g$. Put $\alpha=(D-k)/(2k)$, with $D\ge2k$.
There are a subset $A$ of size $m\ge k$ and a scale
$\rho=W(A)^{1/p}$ such that
\begin{equation}\label{eq:density}
 g\le\rho\le2,\qquad m\ge n(\rho/2)^\alpha .
\end{equation}
If $m\ge2k$, there is an invertible affine map taking $A$ into $\B^D$
such that at least $c_k m^k$ of its $k$-sets have both $p$-volume
at least $c_k$ and exposure gap at least $c_k g/\rho$ relative to
the image of $A$.
\end{lemma}

\begin{proof}
Choose $A\subset X$, $|A|\ge k$, maximizing
$|A|/W(A)^{\alpha/p}$. The edge parallelepiped of any $k$-set has
volume at least $g^p$ by successive orthogonalization, since each
height above a preceding affine span is at least the altitude above the
opposite face. It has volume at most $2^p$ by Hadamard's inequality.
Comparison with $X$ gives \eqref{eq:density}. Assume henceforth that
$m\ge2k$. For every $B\subset A$ with $|B|\ge m/2$ we have
\begin{equation}\label{eq:half}
 W(B)\ge 2^{-p/\alpha}W(A)\ge 2^{-2p}W(A)
\end{equation}
because $\alpha\ge1/2$.

\smallskip\noindent\textit{Step 1. Many simplices have large volume.}
Start with any $a_0\in A$. For $1\le j\le p$ choose $a_j\in A$
maximizing the distance $h_j$ to $\aff\{a_0,\ldots,a_{j-1}\}$.
Write $e_j$ for the unit direction of the orthogonal residual.
Then $h_1\ge\cdots\ge h_p>0$, and
\begin{equation}\label{eq:greedy}
 \prod_{j=1}^p h_j \le W(A)\le (2\sqrt p)^p\prod_{j=1}^p h_j .
\end{equation}
Indeed, for any $k$-tuple the $D\times p$ matrix of its edges
based at the first point has $j$th largest singular value at most
$2\sqrt p\,h_j$. Project its columns onto
$\spanop(e_1,\ldots,e_{j-1})$. The resulting matrix has rank at most
$j-1$, and the error has Frobenius norm at most $2\sqrt p\,h_j$.
Multiplication of the singular values proves the upper estimate.
The greedy tuple proves the lower estimate.

If $B\subset A$ lies within distance $\delta h_j$ of \emph{any}
affine $(j-1)$-plane, the same argument gives the additional factor
$\delta$ for the $j$th singular value of every tuple from $B$.
Consequently $W(B)\le(2\sqrt p)^p\delta W(A)$ when $|B|\ge k$.
Fix $\delta>0$ so small that $(2\sqrt p)^p\delta<2^{-2p}$.
By \eqref{eq:half}, every such tube contains fewer than $m/2$ points.
Choose a new tuple successively, starting anywhere and always staying
outside the tube about the preceding affine span. At least
$m(m/2)^p$ ordered tuples result, each of edge volume at least
$\delta^p\prod h_j\gtrsim_k W(A)$. Call the underlying sets good.

\smallskip\noindent\textit{Step 2. Rescale the coordinates.}
Let $L$ be the positive symmetric map with eigenvalues $h_j$ on $e_j$
and $h_p$ on the orthogonal complement. Put $b_0=\sqrt{p+1}$ and set
\[
 z(x)= b_0^{-1} L^{-1}(x-a_0).
\]
For $x\in A$, $|\ip{x-a_0}{e_j}|\le h_j$, and the residual after
projection onto the first $p$ directions has norm at most $h_p$.
Thus $z(A)\subset\B^D$. The largest factor by which $b_0 L$ expands
$p$-volume is $b_0^p\prod h_j$, the product of its $p$ largest
singular values. Every good simplex therefore has image volume
bounded below by a positive constant depending only on $k$.

\smallskip\noindent\textit{Step 3. Control the transformed normals.}
Fix a good $S$ and its original unit normal $u$. If $x\in A$, append
$x$ to $S$. The edge volume in dimension $p+1$ is at most
\[
 (2\sqrt{p+1})^{p+1}\left(\prod_{j=1}^p h_j\right) h_p .
\]
This follows from the singular-value argument in Step~1, now using
$h_p$ also for the last singular value by monotonicity.
Dividing by the edge volume of $S$ gives
$\dist(x,\aff S)\lesssim_k h_p$. Since $u$ is constant in score
on $\aff S$, it follows that
$|\ip u{x-a_0}|\lesssim_k h_p$ for all $x\in A$.

The matrix with columns $L^{-1}(a_j-a_0)$, $1\le j\le p$, in the
$e_i$ basis is upper triangular with diagonal one and all entries
of modulus at most one. Its inverse has norm bounded in terms of $p$
alone, by the finite geometric series for its strictly triangular part.
Taking inner products with $Lu$ shows that the projection of $Lu$
onto $\spanop(e_1,\ldots,e_p)$ has norm $O_k(h_p)$. The orthogonal
component has norm at most $h_p$. Thus $\norm{Lu}\lesssim_k h_p
\le\rho$, where the last inequality follows from \eqref{eq:greedy}.
The vector $Lu/\norm{Lu}$ exposes the image of $S$ with gap at least
$g/(b_0\norm{Lu})\gtrsim_k g/\rho$, as required.
\end{proof}

\section{The upper bounds}\label{sec:upper}

\begin{proof}[Proof of Theorem~\ref{th:main}, upper bounds]
We first bound the gap for objects in $\B^D$. We can assume
$n\ge D+2k+1$, since the gap is at most two and
$(D+2k)^{2k/(D-k)}$ is bounded in terms of $k$ for $D\ge2k$.
Suppose all $k$-sets have ranking gap at least $g>0$.
Lemma~\ref{lem:face} converts these gaps to exposure gaps.
For $k=1$, Lemma~\ref{lem:pack} applied to all vertices gives
$n\le A_1^D g^{-(D-1)/2}$, as needed.

For $k\ge2$ apply Lemma~\ref{lem:normalize}. If $m\ge2k$,
Lemma~\ref{lem:pack} on the good simplices in the rescaled set gives
\[
 m^k\le B_k^D (\rho/g)^{(D-k)/2}
\]
for a constant $B_k\ge1$. This inequality also holds for $m<2k$
after enlarging $B_k$, since $\rho\ge g$.
With the density exponent chosen in \eqref{eq:density} we obtain
\[
 n^k(\rho/2)^{(D-k)/2}\le m^k\le B_k^D(\rho/g)^{(D-k)/2}.
\]
It follows that $g\le 2 B_k^{2D/(D-k)}n^{-2k/(D-k)}$.
Here $D/(D-k)\le2$, so the constant is uniform in $D$.

Now suppose the signed margin in dimension $D+1$ is at least $s>0$.
Cover $\mathbb S^D$ by at most $3^{D+1}$ Euclidean balls of radius
one with centers on the sphere. Indeed, the half-radius balls about a
maximal one-separated set have disjoint interiors inside a ball of
radius $3/2$. Some center $e$ has $\ip e{v_i}\ge 1/2$ for at least
$N\ge n/3^{D+1}$ objects. For these objects put
\[
  x_i=\tfrac12\left(\frac{v_i}{\ip e{v_i}}-e\right)\in e^\perp .
\]
They have norm at most $\sqrt{3}/2$. If $N>k$, for each $k$-set
among them its signed query $u$ gives gap at least $s$ on the $x_i$.
Indeed, dividing by numbers in $[1/2,1]$ preserves separation at
$\pm s$ before the common translation and scaling by $1/2$.
Projecting $u$ onto $e^\perp$ preserves the new scores, and normalizing
that nonzero projection only increases the gap. The ball estimate gives
\[
 s\le C_k N^{-2k/(D-k)}
 \le C_k\,3^{2k(D+1)/(D-k)} n^{-2k/(D-k)}.
\]
The extra factor is bounded in terms of $k$. When $N\le k$, the same
conclusion follows from $s\le1$ and $n\le k\,3^{D+1}$.
\end{proof}

\section{Constructing a uniform gap}\label{sec:lower}

The parameter $t=\lfloor D/(2k)\rfloor$ counts the number of blocks
available for a degree-$k$ trigonometric curve. We need points whose
\emph{product} of coordinate differences stays large. Ordinary Euclidean
separation would allow a different target to agree with the rejected
point in each block.

\begin{lemma}[Product separation]\label{lem:product}
There is an absolute $a\in(0,1)$ such that for every $n\ge2$ and
$t\ge1$ there are $x_1,\ldots,x_n\in[0,1]^t$ satisfying
\begin{equation}\label{eq:product}
 \prod_{\ell=1}^t |x_{i\ell}-x_{j\ell}|\ge a^t/n
 \qquad(i\ne j).
\end{equation}
\end{lemma}
\begin{proof}
We use Martinet's tower \cite{martinet} as stated by
Wengiel \cite[Lemma~8.6(a)]{wengiel}. Every sufficiently large power
of two $r$ occurs as the degree of a totally real field $K$ with
root discriminant $|\Delta_K|^{1/r}$ bounded by an absolute $R>1$.
In particular we may take $t\le r\le C t$, increasing the absolute
constant $C$ to cover small $t$.

Under the $r$ real embeddings, the ring of integers gives a lattice
$\Lambda\subset\R^r$ of covolume $V=\sqrt{|\Delta_K|}\le R^{r/2}$.
Indeed the trace matrix of an integral basis is the Gram matrix of
its embedding vectors. For every $0\ne w\in\Lambda$,
$\prod_{\ell=1}^r |w_\ell|\ge1$, since the product before absolute
values is a nonzero integer norm. This is the admissible-lattice
principle familiar from Frolov cubature \cite{frolov}.

Set $L=(nV)^{1/r}$. The number of lattice points in a translate of
$[0,L)^r$ averages to $L^r/V=n$ over a fundamental cell. Choose a
translate with at least $n$ points, translate them back and divide by $L$.
Each pair has product of coordinate distances at least $1/(nV)$.
Discard the last $r-t$ coordinates. Every discarded factor was at most
one, so the product on the retained coordinates is at least
$1/(nV)\ge R^{-Ct/2}/n$. Take $a=R^{-C/2}$.
\end{proof}

\paragraph{An elementary alternative.}
The logarithmic order in Corollary~\ref{cor:log} does not require the
field tower. For fixed $y\in[0,1]^t$ and uniform $X$ in the cube,
$\mathbb E\prod_\ell|X_\ell-y_\ell|^{-1/2}\le 3^t$ by integration.
Markov's inequality bounds the volume where the product of distances
is below $9^{-t}n^{-2}$ by $1/n$. Greedily avoiding these sets for
the preceding points gives this weaker product bound. It doubles the
exponent of $n$ in the construction below.

\subsection{The trigonometric blocks}

Let $\T=\R/(2\pi\Z)$ and define
\[
  \phi_k(\theta)=(\cos\theta,\sin\theta,\ldots,\cos k\theta,\sin k\theta),
  \qquad
  \Phi(\theta)=\frac{1}{\sqrt{kt}}
  \big(\phi_k(\theta_1),\ldots,\phi_k(\theta_t)\big),\quad\theta\in\T^t .
\]
The curve $\phi_k$ generates the universal Carath\'eodory orbitope
\cite[Corollary~5.4]{orbitopes}. Each $\Phi(\theta)$ has unit norm.
We use nonnegative trigonometric polynomials to expose selected points
in every block simultaneously.

\begin{proof}[Proof of Theorem~\ref{th:main}, lower bounds]
Choose $x_i$ as in Lemma~\ref{lem:product} and use the angles
$\theta_{i\ell}=\pi x_{i\ell}$. Take $v_i=\Phi(\theta_i)$, padded by
zeros to dimension $D$. For $|S|=k$ define
\begin{equation}\label{eq:poly}
 P_\ell(s)=\prod_{i\in S}\sin^2\!\left(\frac{s-\theta_{i\ell}}{2}\right),
 \qquad P(\theta)=\frac1t\sum_{\ell=1}^t P_\ell(\theta_\ell).
\end{equation}
Then $0\le P\le1$ on $\T^t$, and $P(\theta_i)=0$ for $i\in S$.
For $j\notin S$, the arithmetic-geometric mean inequality, followed by
$\sin(\pi z/2)\ge z$ for $0\le z\le1$, gives
\begin{align}
 P(\theta_j)
 &\ge\left(\prod_{\ell=1}^t P_\ell(\theta_{j\ell})\right)^{1/t}
 \ge \prod_{i\in S}\left(\prod_{\ell=1}^t
      |x_{j\ell}-x_{i\ell}|\right)^{2/t}
 \ge a^{2k} n^{-2k/t}. \label{eq:amgm}
\end{align}
Write $P_\ell(s)=b_\ell+\ip{w_\ell}{\phi_k(s)}$, possible because
the degree is $k$. By Parseval with normalized circle measure,
$b_\ell^2+\norm{w_\ell}^2/2\le1$. Therefore
\[
 P(\theta)=b+\ip{w}{\Phi(\theta)},\qquad
 w=\sqrt{k/t}\,(w_1,\ldots,w_t),\quad \norm w\le\sqrt{2k},
\]
where $b$ is the mean of the $b_\ell$. The vector $w$ is nonzero
by \eqref{eq:amgm}. The query $-w/\norm w$ gives gap at least
$a^{2k} n^{-2k/t}/\sqrt{2k}$. In fact it attains its maximum over
the entire product $\Phi(\T^t)$ at every selected point.

For any configuration with gap $g>0$ the midpoint $b_S$ of the
last accepted and first rejected scores lies in $[-1,1]$.
Replace $v_i$ by $(v_i,1)/\sqrt2$ and $u_S$ by
$(u_S,-b_S)/\sqrt{1+b_S^2}$. The signed margin is at least $g/4$.
This also gives the signed conclusion for the following $k=1$ improvement.

For $k=1$ choose $n$ points separated by $r=n^{-1/(D-1)}/2$
in $\tfrac12\B^{D-1}$. A maximal $r$-separated set covers that ball
by radius-$r$ balls and hence contains at least $n$ points. Lift
$x$ to $(x,\sqrt{1-\norm x^2})$ on the unit sphere. Taking each
object as its own query gives gap at least $r^2/2$, by the chord
length identity for unit vectors.
\end{proof}

\section{Sharpness for queries supporting a product}\label{sec:sharp}

There is an exact exponent for the preceding construction under a
geometric restriction. Optimize over $n$ distinct points
$\Phi(\theta_i)$ and require, for every $S$, a unit query $u_S$ with
\begin{equation}\label{eq:support}
 \ip{u_S}{\Phi(\theta_i)}
 =\max_{\theta\in\T^t}\ip{u_S}{\Phi(\theta)}\qquad (i\in S).
\end{equation}
Other maximizers in the continuous product are allowed. The gap is
measured against the $n-k$ rejected sample points only. Denote the
supremum of the achievable uniform gaps by $\loc_{k,t}(n)$.

\begin{theorem}\label{th:sharp}
For fixed $k,t\ge1$ and $n>k$,
\[
 \loc_{k,t}(n)=\Theta_{k,t}(n^{-2k/t}).
\]
If in each coordinate the $n$ angles are distinct, both constants
can be taken to depend only on $k$, uniformly in $t$.
\end{theorem}

\begin{proof}
The lower construction satisfies \eqref{eq:support}, with distinct
angles in each coordinate. For the upper bound we first find
$k+1$ sample points in a small box such that, in each coordinate,
their angles are either all equal or all distinct.

For completeness, any family of more than $t!\,k^t$ distinct
$t$-element sets contains $k+1$ sets whose pairwise intersections
are all the same. This is the sunflower lemma of Erd\H{o}s and
Rado~\cite{erdosrado}. For $t=1$ it is immediate. Otherwise take a
maximal disjoint subfamily. If it has at most $k$ members, its
union of size at most $tk$ meets every set. Some element belongs
to more than $(t-1)!\,k^{t-1}$ sets. Delete it from those sets and
use induction, then restore it. Apply this statement to the sets
$\{(\ell,\theta_{i\ell}):1\le\ell\le t\}$ to get the required
coordinate pattern.

Put $B=t!\,k^t$, or $B=k$ in the distinct-coordinate case, where
any $k+1$ points work. If $n\le B$ the bound follows from the
trivial gap bound of two, with a constant depending on $k,t$.
Otherwise partition each circle into
$q=\lfloor(n/(B+1))^{1/t}\rfloor$ equal half-open arcs.
Some box contains at least $B+1$ points. Choose the indicated $k+1$
points there and call their indices $S\cup\{j\}$, with $|S|=k$.
Each arc has length
\[
 h=2\pi/q\le 4\pi(B+1)^{1/t}n^{-1/t}.
\]
For $B=k$, the prefactor is at most $4\pi(k+1)$ for every $t$.

Write a supporting unit query as $u=(u_1,\ldots,u_t)$ in blocks and
$f_\ell(s)=\ip{u_\ell}{\phi_k(s)}$. Since the coordinates vary
independently in \eqref{eq:support}, every selected angle in block
$\ell$ maximizes $f_\ell$. In a constant coordinate the rejected
point $j$ has zero deficit. In a distinct coordinate,
$Q_\ell=\max f_\ell-f_\ell$ is a nonnegative trigonometric polynomial
of degree at most $k$ with $k$ distinct zeros. Hence
\[
 Q_\ell(s)=c_\ell\prod_{i\in S}\sin^2\!\left(\frac{s-\theta_{i\ell}}2\right),
 \qquad 0\le c_\ell\le4^k\norm{u_\ell}.
\]
Indeed, unless $Q_\ell$ vanishes identically, multiplying by
$z^k$ for $z=e^{is}$ gives an ordinary polynomial of degree at most
$2k$ with $k$ double roots, since the derivative vanishes at each
minimum. This determines it up to scale. The top Fourier coefficient
of the product has modulus $4^{-k}$, and that of $Q_\ell$ is at
most $\norm{u_\ell}$.

It follows that $Q_\ell(\theta_{j\ell})\le h^{2k}\norm{u_\ell}$.
The gap for $S$ is at most the deficit of $j$, hence at most
\[
 \frac{h^{2k}}{\sqrt{kt}}\sum_{\ell=1}^t\norm{u_\ell}
 \le h^{2k}/\sqrt{k}. \qedhere
\]
\end{proof}

\subsection{One block without the support condition}

When $t=1$ the same rate holds for arbitrary unit queries on the
given curve. Alternating accepted and rejected points replace the
double roots in the preceding proof.

\begin{proposition}\label{prop:one}
For $n$ objects constrained to lie on $\phi_k(\T)/\sqrt{k}$,
the optimal uniform ranking gap is $\Theta_k(n^{-2k})$.
\end{proposition}
\begin{proof}
The lower bound follows from \eqref{eq:amgm}. Assume $n\ge2k+1$
and distinct objects, since repeated objects cannot have positive gap.
Among the $n$ cyclic runs of $2k+1$ consecutive angles there is one
of span $h\le4\pi k/n$ because each elementary spacing is
counted $2k$ times. Unwrap this run as $s_0<\cdots<s_{2k}$ and
select the odd indices. For a query giving gap $g>0$, subtract the
midpoint of the two boundary scores from its score function to get
$f$. Then $f(s_i)\ge g/2$ at odd indices and $f(s_i)\le-g/2$
at even indices. All summands in the divided difference have the
same sign, so for some $\xi\in(s_0,s_{2k})$,
\[
 \frac{g}{2h^{2k}}
 \le\left|\sum_{i=0}^{2k}\frac{f(s_i)}
              {\prod_{j\ne i}(s_i-s_j)}\right|
 =\frac{|f^{(2k)}(\xi)|}{(2k)!}
 \le\frac{k^{2k}}{(2k)!}.
\]
The equality follows by applying Rolle's theorem $2k$ times to
$f$ minus its interpolating polynomial. The derivative estimate
follows by differentiating the normalized curve and using the unit
query norm. Enlarging the constant covers $k<n<2k+1$.
\end{proof}

\newpage
\section{What remains open}

For fixed $k\ge2$ and $t\ge1$, specialize to $D=2kt$. The exponents in the
unrestricted bounds become $2k/t$ and $2/(2t-1)$. Two questions
separate the potential sources of improvement.
\begin{enumerate}
\item For $t\ge2$, can one improve the exponent $2k/t$ on the same
product by requiring a gap only on the finite sample?
\item Already for $k=2$ and $D=4$, can a configuration off the
trigonometric moment curve achieve a gap asymptotically larger than
$n^{-4}$? Conversely, can the $O(n^{-2})$ upper bound be lowered?
\end{enumerate}
Theorem~\ref{th:sharp} and Proposition~\ref{prop:one} address different
restrictions. Neither imposes an upper bound of order $n^{-2k/t}$
on arbitrary configurations in $\R^{2kt}$. The results also leave
open a dimension--margin tradeoff with sharp dependence on growing $k$.

\medskip
\noindent\textit{Preparation note.}
This manuscript, including the proposed proofs, was generated by an
OpenAI model. It has not undergone independent human peer review.

\pdfbookmark[1]{References}{references}

\end{document}